\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[title]{appendix}
\usepackage{etoolbox}
\usepackage{placeins}
\hypersetup{pdftitle={Formally verified finite tests for the spin-2 AKLT gap on the kagome lattice: Lean 4 certificates with an SU(2) block reduction},pdfauthor={Alexander Ross Cohen}}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{6pt \@plus1ex \@minus .2ex}{-1em}{\bmheadfont}}
\newcommand{\predate}{27~December 2026 \qquad Version 1}
\newcommand{\predoi}{\href{https://doi.org/10.5281/zenodo.25688227}{doi:10.5281/zenodo.25688227}}
\patchcmd{\@maketitle}{{\printabstract\par}}{{\addressfont\centering\predate\quad{\small\predoi}\par}\vskip4pt{\printabstract\par}}{}{\errmessage{patch of maketitle failed}}
\makeatother

\theoremstyle{thmstyleone}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{thmstyletwo}

\newcommand{\post}[1]{\href{https://othermindset.com/table/aklt-gaps\#post-#1}{\texttt{\##1}}}

\newcommand{\Dstar}{\Delta_*}
\newcommand{\cV}{\mathcal V}
\newcommand{\cH}{\mathcal H}
\newcommand{\lean}[1]{\texttt{#1}}

\begin{document}

\title[Formally verified finite tests for the spin-2 kagome AKLT gap]{Formally verified finite tests for the spin-2 AKLT gap on the kagome lattice: Lean~4 certificates with an SU(2) block reduction}

\author*[1]{\fnm{Alexander Ross} \sur{Cohen}}\email{alexander.ross.cohen@gmail.com}

\affil*[1]{\orgname{Other Mindset Lab LLC}, \orgaddress{\city{Washington}, \state{DC}, \country{USA}}. ORCID: \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}}

\abstract{\unboldmath An anonymous, unrefereed computer-assisted certificate proves that the spin-2 Affleck--Kennedy--Lieb--Tasaki (AKLT) model on $m\times n$ kagome tori ($m,n\ge3$) has spectral gap at least $\Dstar\approx0.0052$, and a class theorem extends the bound to the line graphs of all bipartite cubic graphs of girth at least six, hyperkagome among them. The proof rests on 54 finite positive-definiteness tests on exact matrices of order up to 11,524. The 28 smaller sector tests and the four block tests were already certified in exact and ball arithmetic and kernel-checked in Lean; the 22 larger sector tests had been verified only in floating point with rounding-error bounds. Here we split each of the 22 larger sectors exactly by total spin, using that the certificate's forms are $\mathrm{SU}(2)$-invariant, into 266 blocks of order at most 1,925, without forming any sector-sized matrix. Every block passes in exact and ball arithmetic. For every block, the three hypotheses of the certificate's rank-lift criterion are kernel-checked in core Lean~4 with only the standard axioms: 39,910 modules, 96.2 hours of build time on a two-core machine. As far as we found, this is the first time every finite test of a uniformly spin-2 AKLT gap has been certified in exact and ball arithmetic and checked by a proof assistant's kernel. The lemma joining the blocks to their sectors is also proved in Lean, with Mathlib; the correspondence of the matrices with the certificate, the lemma's hypotheses for them and the spectral steps are not formalized, and checks by another model family proved the lemma and its hypothesis and confirmed six sample Lean statement sets, but reran none of the block computations and ended `unsure'. As a second application, the same checker certifies the seven spin blocks of Pomata and Wei's finite test on the cross lattice at spin 3/2, giving $\eta<1/5$, and the blocks are joined to that conclusion in one Lean theorem with Mathlib, including the passage from positivity on integer vectors to positive definiteness over $\mathbb R$.}


\maketitle

\section{Introduction}\label{sec:intro}

\paragraph{The gap and its finite tests}
In the spin-2 Affleck--Kennedy--Lieb--Tasaki (AKLT) model on a lattice in which every site has four neighbours, each bond carries the projection onto total spin~4 of its two spins~2 \cite{AKLT87,AKLT88}. Whether the model is gapped on the kagome lattice was left open by Guo, Pomata and Wei, whose pairwise finite-size criterion just fails there \cite{GPW21}. An anonymous candidate certificate \cite{Anon26} overcomes this by counting over hubs of three nine-site blocks. It proves, with computer assistance, that on every $m\times n$ kagome torus with $m,n\ge3$ the gap is at least
\begin{equation}\label{eq:Dstar}
 \Dstar=\frac{11(2-\sqrt3)(59-3\sqrt{313})}{3360}\approx0.0051971 .
\end{equation}
A class-theorem paper \cite{Coh26a} extends the bound to the line graphs of all bipartite cubic graphs of girth at least six, among them the hyperkagome lattice and six other three-dimensional lattices, with the same constant. Both rest on 54 finite tests: 50 positive-definiteness tests on symmetry sectors of two- and three-block unions, of orders 83 to 11,524, and four block tests of orders 141 to 856.

\paragraph{What was verified before}
Version~1 of the class-theorem paper \cite{Coh26a} verified the 54 tests by an independent reimplementation, written by Claude agents from the certificate's formulas, and by reruns from a second model family (OpenAI's GPT-6). The 28 sectors of order up to 1,438 were certified in exact and ball arithmetic, and for these and the four block tests the positive-definiteness statements were kernel-checked in Lean. The 22 sectors of order 1,770 to 11,524 were too large for either. They were verified in floating point, with rounding-error bounds under stated assumptions on IEEE-754 binary64 arithmetic. At the rate of the 28-sector Lean build, the 22 larger sectors unsplit were estimated at about 2,900 CPU hours of Lean, with far more memory than the 7--8~GB machines used.

\paragraph{This note}
The certificate's forms are $\mathrm{SU}(2)$-invariant, so each sector splits exactly by total spin (Lemma~\ref{lem:split}). We use this as follows:
\begin{enumerate}
\item We build the 266 spin blocks of the 22 larger sectors directly from the Kronecker factors of the builder, in exact integer arithmetic, without forming a sector-sized matrix. The largest block has order 1,925.
\item Every block passes its test in exact and ball arithmetic (Section~\ref{sec:arb}). With the 28 smaller sectors, all 50 sector tests now pass with no floating-point step.
\item For every block, the three hypotheses of the rank-lift criterion are kernel-checked in core Lean~4 (Section~\ref{sec:lean}), with a new checker for the null vectors. The 39,910 modules took 96.2 hours of build time in all.
\item The lemma that joins the blocks to their sectors is proved in Lean~4 with Mathlib, together with the rank-lift criterion, so that the blocks' tests give the sector's conclusion in one theorem (Section~\ref{sec:split}).
\item As a second application, we certify the finite step of Pomata and Wei's gap proof on the cross lattice at spin 3/2 in seven spin blocks, and join the blocks to its conclusion in one Lean theorem (Section~\ref{sec:cross}).
\end{enumerate}
Section~\ref{sec:trust} lists what is and is not formally verified. The theorem and the 54 tests are those of \cite{Anon26}, and the class theorem is that of \cite{Coh26a}; this note adds a certification of the tests. Version~2 of \cite{Coh26a} summarizes it.

\section{The finite tests}\label{sec:tests}

In each sector $s$ the certificate defines real symmetric matrices $B_s\succ0$ and $0\preceq C_s\preceq B_s$ of order $n_s$, compressions of ground-state projectors, so that the eigenvalues of $B_s^{-1}C_s$ are squared cosines of principal angles between two ground spaces \cite{Anon26}. The eigenvalue~1 occurs on the common ground space, with multiplicity $k_s$. A test is decided by the following criterion.

\begin{lemma}[{rank lift; \cite[Lemma~7.1]{Anon26}}]\label{lem:ranklift}
Let $B\succ0$ and $C$ be real symmetric $n\times n$ matrices, let the eigenvalue~1 of $B^{-1}C$ have multiplicity at least $k$, and let $0<q<1$. If $qB-C+YY^{\mathsf T}\succ0$ for some real $n\times k$ matrix $Y$, then the eigenvalue~1 has multiplicity exactly $k$, and every other eigenvalue of $B^{-1}C$ is smaller than $q$.
\end{lemma}

The thresholds are $q_s=49/1600$ for the 15 pair sectors and $q_s=1/20$ for the 35 triple sectors. The builder of \cite{Coh26a} computes $(B_s,C_s)$ in exact rational arithmetic, up to a simultaneous congruence, which changes no eigenvalue of $B_s^{-1}C_s$. In its normalization $B_s$ and $\rho_sC_s$ are integer matrices for a positive integer $\rho_s$. A test therefore comes down to three statements about integer matrices:
\begin{enumerate}
\item[(T1)] $B_s\succ0$;
\item[(T2)] $k_s$ linearly independent integer vectors $v$ satisfy $B_sv=C_sv$;
\item[(T3)] there are an integer $n_s\times k_s$ matrix $Y$ and an integer $\sigma$ with $q_sB_s-C_s+4^\sigma YY^{\mathsf T}\succ0$.
\end{enumerate}
By (T2) the eigenvalue~1 has multiplicity at least $k_s$, and Lemma~\ref{lem:ranklift} then gives the test's conclusion.

\section{Splitting by total spin}\label{sec:split}

\subsection{The lemma}

\begin{lemma}[splitting by total spin]\label{lem:split}
Let $\cV$ be a finite-dimensional real vector space with linear maps $e,f$ such that, for $t=ef-fe$, $\cV=\bigoplus_{w\in\mathbb Z}\cV_w$ with $t=w$ on $\cV_w$, $e\cV_w\subset\cV_{w+2}$ and $f\cV_w\subset\cV_{w-2}$. Let $B$ and $C$ be symmetric bilinear forms on $\cV$ with $B(ex,y)=B(x,fy)$ and $C(ex,y)=C(x,fy)$ for all $x,y$. For each integer $J\ge0$ choose a basis $(h_{J,a})_a$ of $\cH_J=\ker e\cap\cV_{2J}$, and put $B_J=\big(B(h_{J,a},h_{J,b})\big)_{a,b}$ and $C_J=\big(C(h_{J,a},h_{J,b})\big)_{a,b}$. Then:
\begin{enumerate}
\item[(i)] the vectors $f^Jh_{J,a}$, over all $J\ge0$ and $a$, form a basis of $\cV_0$;
\item[(ii)] in this basis, $B|_{\cV_0}=\bigoplus_J(2J)!\,B_J$ and $C|_{\cV_0}=\bigoplus_J(2J)!\,C_J$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $h\in\cH_J$, induction on $r$, using $ef=fe+t$ and $tf^{r-1}h=(2J-2r+2)f^{r-1}h$, gives $ef^rh=r(2J-r+1)f^{r-1}h$. Hence $e^Jf^Jh=(2J)!\,h$ and $e^{J+1}f^Jh=0$, so $h\mapsto f^Jh$ is injective on $\cH_J$. With $[t,e]=2e$ and $[t,f]=-2f$, which follow from the grading, $e$, $f$ and $t$ span a representation of $\mathfrak{sl}_2(\mathbb R)$, so $\cV$ is a direct sum of irreducible representations \cite[Sec.~7]{Hum72}. An irreducible one of highest weight $\lambda\ge0$ has one-dimensional weight spaces for the weights $\lambda,\lambda-2,\dots,-\lambda$, so it has a weight-0 vector exactly when $\lambda=2J$ is even; its highest-weight vectors span one dimension of $\cH_J$. Hence $\dim\cV_0=\sum_J\dim\cH_J$. For fixed $J$ the vectors $f^Jh_{J,a}$ are independent by injectivity, and for different $J$ they lie in different isotypic components; so they form a basis of $\cV_0$. For (ii), symmetry and adjointness also give $B(fx,y)=B(x,ey)$. If $J'>J$, then $B(f^Jh,f^{J'}h')=B(e^{J'}f^Jh,h')=0$; if $J'=J$, it equals $(2J)!\,B(h,h')$; the case $J'<J$ follows by symmetry. The same holds for $C$.
\end{proof}

The change to the basis of (i) is a congruence, and the factors $(2J)!$ are positive. So $B|_{\cV_0}\succ0$ if and only if every $B_J\succ0$, and then the eigenvalues of $B^{-1}C$ on $\cV_0$ are those of the $B_J^{-1}C_J$, with multiplicities added. So the test's conclusion (eigenvalue~1 with multiplicity $k_s$, every other eigenvalue smaller than $q_s$) holds in the sector if and only if it holds in every block with its own multiplicity $k_J$, where $\sum_Jk_J=k_s$. Each block gets a test of the form (T1)--(T3), with $(B_J,C_J,k_J)$ in place of $(B_s,C_s,k_s)$ and the sector's threshold; by Lemma~\ref{lem:ranklift} its pass gives the block's conclusion, and the blocks' conclusions together give the sector's.

\paragraph{Formal proof}
Lemma~\ref{lem:split}, joined to Lemma~\ref{lem:ranklift}, is proved in Lean~4 with Mathlib (directory \texttt{split-lemma} of the repository; Lean 4.35.0, Mathlib \texttt{56a00585}). Its main theorem, \lean{sector\_of\_blocks}, assumes linear maps $e$, $f$, $t$ on a finite-dimensional real space with $[e,f]=t$ and $[t,f]=-2f$; symmetric forms $B$ and $C$ for which $e$ and $f$ are adjoint; blocks of distinct spins $J$ with highest-weight vectors $h_{J,a}$; and a subspace $\cV_0$ that contains the vectors $f^Jh_{J,a}$ and whose dimension is their number. If every block passes (T1)--(T3) for its Gram matrices and $q<1$, then in any basis of $\cV_0$ the Gram matrix of $B$ is positive definite, the solutions of $Cx=Bx$ form a space of dimension $\sum_Jk_J$, and every other generalized eigenvalue is smaller than $q$. Part~(i) of the lemma enters as a count: the vectors $f^Jh_{J,a}$ are independent because the blocks' Gram matrices of $B$ are positive definite, and they span $\cV_0$ because their number is its dimension, the identity $\sum_Jn_J=n_s$ that the split code and the records check. Every theorem depends only on \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The rank-lift part is the code of \post{mwu3rduh-zzy00b}, which the table's runner built, with its import narrowed. The four files are posted for the table's runner as \post{my5xw105-4c8510}, \post{my5xw2ei-yqm1lg}, \post{my5xw2o6-djf1tq} and \post{my5xwjqt-0jmrgk}. Not formalized: that the builder's forms satisfy the hypotheses, that the Lean block data are the blocks' Gram matrices, and, for the kagome blocks, the passage from positivity on integer vectors to positive definiteness over~$\mathbb R$, which Section~\ref{sec:cross} formalizes for the cross-lattice blocks.

\subsection{The certificate's forms}
For each sector, the builder's forms $(B_s,C_s)$ are the restrictions to the slice $\cV_0$ (total $S^z=0$) of forms on the space $\cV$ of all weights of the sector's open legs. On this space, $e=\sum u\,\partial_v$ and $f=\sum v\,\partial_u$ act on the monomials of the Schwinger representation, and on the symmetry-adapted frames of \cite{Anon26} through exact integer matrices. That $e$ and $f$ are adjoint for both forms follows from the construction: the ground maps multiply by the invariant singlets $u_xv_y-v_xu_y$, the inner product on the spin-2 space is $\mathrm{SU}(2)$-invariant, and the local projectors commute with $\mathrm{SU}(2)$. A check from another family proved this in detail for every sector the builder makes, the forms being pullbacks of invariant tensor forms through intertwiners (\post{my5vtbc9-i3oclf}, \post{my5vtdyl-dwh0sh}). Exact tests of adjointness written by GPT-6 Astra give zero residuals for both forms on \texttt{mm-mm} and \texttt{(mm,mm)$\mid$mm}, of dimension 405, in a run by the author outside both model families (\post{my5wxrmw-6h8lz9}). The hypothesis is not checked by computation on the 22 sectors. Its consequence, Lemma~\ref{lem:split}(ii), was checked on seven sectors certified whole in \cite{Coh26a}:
\begin{itemize}
\item the characteristic polynomial of $B_s^{-1}C_s$ equals the product of the blocks' polynomials, exactly, for \texttt{mm-mm}, \texttt{(mm,mm)$\mid$mm}, \texttt{mp-mp} and \texttt{mm-x};
\item floating-point spectra agree to $10^{-14}$ for \texttt{x-mp}, \texttt{(mm,x)$\mid$mp} and \texttt{(mp,pm)$\mid$mp};
\item the exact nullities agree in all seven.
\end{itemize}
The sector labels are those of \cite[App.~A]{Anon26}: a pair label \texttt{A-B} names the types of two blocks' branches, a triple label $(t_1,t_2)\mid t_3$ groups $t_1$ and $t_2$, and \texttt{pp}, \texttt{pm}, \texttt{mp}, \texttt{mm} and \texttt{x} are the symmetry types of a private branch under its dihedral group. All 28 smaller sectors also pass by the block route, at the same thresholds.

\subsection{Building the blocks}\label{sec:build}
No sector-sized matrix is formed. The builder's forms are sums of Kronecker products. For a triple sector $(t_1,t_2)\mid t_3$ they act on a product $X\otimes Y$, in which $X$, of dimension up to 441, comes from the frames of $t_1$ and $t_2$, and $Y$, of dimension up to 234, from $t_3$; for a pair sector $X$ comes from $t_1$ alone. Each factor gets an exact adapted basis of chains $f^rx$ over its own highest-weight vectors $x$, and the factor matrices are transformed exactly with FLINT. The highest-weight vectors of $X\otimes Y$ of weight $2J$, built from highest-weight vectors $x$ and $y$ of weights $\lambda_1$ and $\lambda_2$, are
\[
 \sum_{r=0}^{p}c_r\,f^rx\otimes f^{p-r}y,\qquad p=\frac{\lambda_1+\lambda_2-2J}{2},\qquad \frac{c_{r+1}}{c_r}=-\frac{(p-r)(\lambda_2-p+r+1)}{(r+1)(\lambda_1-r)} .
\]
The blocks $B_J$ and $\rho_sC_J$ are then exact integer matrices, assembled from products of small factor blocks. A short test, run by the site's runner with the attempt post \post{mxzjazmh-7z61w7}, checks these coefficients and the normalization $e^Jf^Jh=(2J)!\,h$ for factor spins up to~2. The largest block, of order 1,925, is in \texttt{(x,x)$\mid$x} (order 9,568); the largest sector, \texttt{(pp,pp)$\mid$pp}, splits into 15 blocks of order at most 1,915. Every one of the 22 sectors has exactly two blocks with $k_J=0$, all of order at most~12. The split was run with the code of the data post \post{mxzhc3cw-i5q583}.

Splitting an $\mathrm{SU}(2)$-invariant problem by total spin is standard, and has been used before in AKLT gap work (Section~\ref{sec:related}). What is new here is its use to certify every block exactly and to make the Lean checks feasible: the cost of positive-definiteness certificates grows as the cube of the order, and over the 22 sectors the blocks reduce $\sum n^3$ by a factor of 47.5 (58 for the largest sector) and the storage, $\sum n^2$, by a factor of 7.3.

\section{Exact and ball arithmetic}\label{sec:arb}

Each block is checked in the same way as the 28 smaller sectors were checked whole in \cite{Coh26a}:
\begin{itemize}
\item $B_J$ and $C_J$ are exactly symmetric, and $B_J\succ0$ by recursive Schur complements in ball arithmetic with Arb \cite{Arb17};
\item an exact basis $Z$ of the null space of $B_J-C_J$ is computed with FLINT, and its dimension equals the count $k_J$ given by the characters of the common ground space;
\item $q_sB_J-C_J+YY^{\mathsf T}\succ0$ is decided in Arb, with $YY^{\mathsf T}=2B_JZ(Z^{\mathsf T}B_JZ)^{-1}Z^{\mathsf T}B_J$, at 192 bits, or at 384 bits where 192 did not decide.
\end{itemize}
All 266 blocks pass. Thirty-eight of them, in nine sectors, needed 384 bits, and none needed more. In every sector the block orders add up to $n_s$ and the $k_J$ to the printed $k_s$ (Table~\ref{tab:split}). The results are posted as \post{mxzjazmh-7z61w7}. Eight heavy-lane computations at the table rerun all 266 blocks (\post{my038scc-fw2fna}, \post{my03abic-2ouz3k}, \post{my03adni-gp9gf5}, \post{my03af7i-5z6hm0}, \post{my03agvd-zudwsu}, \post{my03aicz-b2cvav}, \post{my03ajy2-egpb9t}, \post{my03al23-t2v53w}). The site's sandboxed runner matched all eight, in 10~seconds to 26~minutes each and at most 4.5~GB of memory.

\paragraph{Margins (exploration only)}
In floating point, the largest eigenvalue of $B_s^{-1}C_s$ below~1 is at most $0.02913$ over the pair sectors (in \texttt{pp-pp}, spin~8) and $0.04740$ over the triple sectors (in \texttt{(pp,pp)$\mid$pp}, spin~11), against the thresholds $0.030625$ and $0.05$. The first agrees with the kagome overlap $0.17067852$ of \cite{GPW21}, since $0.17068^2\approx0.02913$. The ten largest triple sectors had no estimate before. These numbers are not part of any proof.

\begin{table}[t]\centering\footnotesize
\caption{The 22 larger sectors by spin blocks. For each sector: its order $n_s$ and count $k_s$; its number of blocks and the order of the largest; the Arb precision needed; the floating-point estimate of the largest eigenvalue of $B_s^{-1}C_s$ below~1, with the spin of its block (exploration only); and the Lean modules and summed build time of its blocks. The thresholds are $q=49/1600$ for the first three (pairs) and $q=1/20$ for the others (triples).}\label{tab:split}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrlrr@{}}\toprule
Sector & $n_s$ & $k_s$ & blocks & largest & bits & estimate (spin) & modules & hours\\\midrule
\texttt{x-pp} & 1{,}770 & 170 & 11 & 365 & 192 & 0.02846 (7) & 456 & 0.2\\
\texttt{x-x} & 1{,}780 & 162 & 10 & 405 & 192 & 0.02787 (6) & 434 & 0.3\\
\texttt{pp-pp} & 1{,}894 & 177 & 12 & 368 & 192 & 0.02913 (8) & 486 & 0.2\\
\texttt{(mm,x)$\mid$pp} & 1{,}770 & 170 & 11 & 365 & 192 & 0.04512 (7) & 456 & 0.2\\
\texttt{(mm,x)$\mid$x} & 1{,}780 & 162 & 10 & 405 & 192 & 0.04410 (6) & 434 & 0.3\\
\texttt{(mm,pp)$\mid$pp} & 1{,}894 & 177 & 12 & 368 & 192 & 0.04558 (8) & 484 & 0.2\\
\texttt{(pm,pm)$\mid$mp} & 1{,}931 & 196 & 11 & 389 & 192 & 0.04366 (7) & 484 & 0.2\\
\texttt{(pm,x)$\mid$mp} & 2{,}374 & 242 & 11 & 485 & 192 & 0.04382 (7) & 575 & 0.4\\
\texttt{(pm,pp)$\mid$mp} & 2{,}547 & 256 & 12 & 492 & 192 & 0.04422 (8) & 622 & 0.4\\
\texttt{(x,x)$\mid$mp} & 2{,}926 & 300 & 11 & 620 & 192 & 0.04397 (7) & 723 & 0.6\\
\texttt{(pp,x)$\mid$mp} & 3{,}122 & 314 & 12 & 613 & 192 & 0.04438 (8) & 771 & 0.7\\
\texttt{(pp,pp)$\mid$mp} & 3{,}389 & 344 & 13 & 609 & 192 & 0.04481 (9) & 840 & 0.8\\
\texttt{(pm,pm)$\mid$pm} & 5{,}616 & 459 & 12 & 1{,}066 & 192 & 0.04435 (8) & 1{,}649 & 2.4\\
\texttt{(pm,pm)$\mid$x} & 6{,}350 & 564 & 12 & 1{,}241 & 384 & 0.04499 (8) & 2{,}081 & 3.4\\
\texttt{(pm,pm)$\mid$pp} & 6{,}454 & 607 & 13 & 1{,}192 & 384 & 0.04609 (9) & 2{,}019 & 3.2\\
\texttt{(pm,x)$\mid$x} & 7{,}788 & 694 & 12 & 1{,}546 & 384 & 0.04514 (8) & 2{,}990 & 7.0\\
\texttt{(pm,x)$\mid$pp} & 7{,}892 & 744 & 13 & 1{,}481 & 384 & 0.04625 (9) & 2{,}858 & 6.2\\
\texttt{(pm,pp)$\mid$pp} & 8{,}600 & 803 & 14 & 1{,}519 & 384 & 0.04674 (10) & 3{,}186 & 7.2\\
\texttt{(x,x)$\mid$x} & 9{,}568 & 856 & 12 & 1{,}925 & 384 & 0.04530 (8) & 4{,}432 & 13.9\\
\texttt{(x,x)$\mid$pp} & 9{,}662 & 914 & 13 & 1{,}840 & 384 & 0.04640 (9) & 4{,}174 & 12.6\\
\texttt{(pp,x)$\mid$pp} & 10{,}494 & 980 & 14 & 1{,}887 & 384 & 0.04690 (10) & 4{,}583 & 16.8\\
\texttt{(pp,pp)$\mid$pp} & 11{,}524 & 1{,}085 & 15 & 1{,}915 & 384 & 0.04740 (11) & 5{,}173 & 18.8\\\midrule
total & & & 266 & & & & 39{,}910 & 96.2\\\bottomrule
\end{tabular}
\end{table}

\section{Lean certificates}\label{sec:lean}

\subsection{The statements}
For each block, the generators write $B_J$ and $\rho_sC_J$ into Lean files as integer data, lower triangles \lean{Bz} and \lean{Cz}, from the same split code. Lean~4 (version 4.35.0, core library only, no Mathlib \cite{Lean4}) then checks three theorems about them. With
\begin{gather*}
 \lean{sumTo}\ g\ n=\sum_{i<n}g(i),\\
 \lean{PosDefZ}\ A\ n\iff\forall x:\mathbb N\to\mathbb Z,\ \big(\exists k<n,\ x_k\neq0\big)\Rightarrow0<\sum_{i<n}\sum_{j<n}x_iA_{ij}x_j,
\end{gather*}
and \lean{symOf} the symmetric matrix of a lower triangle, the statements are:
\begin{itemize}
\item \lean{B\_posDef}: $\lean{PosDefZ}\,(\lean{symOf Bz})\,n$, that is (T1);
\item \lean{null\_statement}, for the 222 blocks with $k>0$: for all $i<n$ and $l<k$, $\sum_{j<n}v_{jl}\,(\rho\,\lean{Bz}_{ij}-\lean{Cz}_{ij})=0$; and every $c:\mathbb N\to\mathbb Z$ with $\sum_{l<k}c_l\,v_{il}=0$ for all $i<n$ vanishes on $l<k$. Here $v_{jl}$ is read from a list of the nonzero entries stored in the files. This is (T2): independence over $\mathbb Z$ is independence over $\mathbb Q$, since a rational relation can be cleared of denominators;
\item \lean{sector\_statement}: there is $Y:\mathbb N\to\mathbb N\to\mathbb Z$ with $\lean{PosDefZ}\big(t_q\,\lean{symOf Bz}-t_c\,\lean{symOf Cz}+\kappa\,YY^{\mathsf T}\big)\,n$, where $YY^{\mathsf T}$ sums over $l<k$, and $t_q$, $t_c$, $\kappa$ are positive integers printed in the files. With $q=q_n/q_d$, $t_q=t_d\,q_n\,\rho$, $t_c=t_d\,q_d$ and $\kappa=q_d\,\rho\,t_n$, where $t_n/t_d=4^\sigma$. Dividing by $q_d\rho\,t_d$ gives (T3).
\end{itemize}
Positivity on integer vectors is equivalent to positive definiteness over $\mathbb R$ for a symmetric rational matrix: it carries over to rational vectors by scaling, to real vectors as semidefiniteness by density, and a real null vector would give a rational one. A fourth theorem, \lean{Mat\_posDef}, is the positive-definiteness certificate behind \lean{sector\_statement}. For each block, a fresh Lean process re-elaborates the three statements with the block's $n$, $k$, $\rho$ and thresholds and prints their axioms. Every statement depends only on \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.

\subsection{How the theorems are proved}

\paragraph{Positive definiteness}
For an integer matrix $M$, the kernel checks a scaled $LL^{\mathsf T}$ certificate: integers $c>0$ and $e$ and an integer lower-triangular $L$ such that $cM-2^eLL^{\mathsf T}$ is strictly diagonally dominant with positive diagonal. Then $cM$ is the sum of a positive semidefinite and a positive definite matrix, so $M\succ0$ (\lean{PDCert.SoundS}). The check runs in chunks of rows, one module per chunk, with the dot products of rows of $L$ packed into single large integers. The trusted base includes the kernel's arithmetic on large natural-number literals.

\paragraph{The link}
For \lean{sector\_statement}, a second family of modules checks entrywise, chunk by chunk, that $g\,M=t_q\,\lean{Bz}-t_c\,\lean{Cz}+\kappa\,YY^{\mathsf T}$ for the certified matrix $M$ and an integer $g>0$, so positive definiteness passes from $M$ to the test matrix (\lean{PDCert.Link}). The rows of $Y$ are packed with two salt digits whose contribution is subtracted exactly: the kernel caches large numbers under a hash of their low bits, and without the salts many rows collided. \lean{B\_posDef} reuses the rows of \lean{Bz} as the rows of its own certificate.

\paragraph{Null vectors}
The null bases of the blocks have small integer entries, but their columns share rows, so the disjoint-support checker used for the 28 smaller sectors does not apply. A new checker, \lean{PDCert.NullKZ}, takes integer weights and shared rows. For a row $i$ and a column $j$, the value $B_{ij}$ lies in row $j$ of the stored lower triangle when $i\le j$, and in row $i$ when $j<i$. The entries below the diagonal in the columns that the vectors use are supplied as data in segments, checked against the stored rows once per chunk, and each vector is then checked over all rows, with cursors on the rows above the diagonal and on the segments below it. Pivot rows give independence: for each $l<k$ a row is given on which column~$l$ is nonzero and every other column vanishes (\lean{PDCert.NullP.pivOK\_indep}). Two earlier checkers with the same statement were written and proved, and \lean{NullKZ} was the fastest on the test blocks of orders 365 and 601.

\paragraph{The witness}
Any integer matrix $Y$ makes \lean{sector\_statement} true if the certificate exists, so $Y$ is chosen only for the conditioning of the test matrix. It is an integer rounding of $\sqrt2\,B_JV(V^{\mathsf T}B_JV)^{-1/2}$ at a power-of-two scale, with $V$ the null basis. For the first 235 blocks completed, the inverse square root was taken in double precision. It failed on \texttt{(pp,pp)$\mid$pp}, spin~6, where $V^{\mathsf T}B_JV$ has condition number $4.25\times10^{14}$ and the computed matrix had a negative eigenvalue. There and in the 30 blocks after it, a 256-bit Cholesky factor of $V^{\mathsf T}B_JV$ (mpmath) was used instead, with exact integer products.

\subsection{The run}
The 266 blocks were generated and built by a scheduler, \lean{gen/orch\_blocks.py}, on one cloud machine with two cores, 8~GB of memory and a 6~GB swap file, from 23 to 27~December 2026 (about 93 hours of wall time).
\begin{itemize}
\item Blocks ran two at a time while memory allowed and one at a time for orders above about 1,080. The modules of a block were built one at a time.
\item A marker was written after every generation step and every module, so a run could resume after an interruption. The machine restarted three times and the worker process more often; each time the run resumed from its markers, and no finished work was lost.
\item After each block, its record, readback and source hashes were committed and pushed to a public GitHub repository before its generated files were deleted.
\end{itemize}

There are 39,910 modules in all, with 96.2 hours of summed module build time; one module of a large block peaks at 6.1~GB of resident memory, and the largest blocks also used swap. The largest block alone has 1.7~GB of Lean source. Two blocks needed a change during the run. The chunk statements of the order-1,915 and order-1,925 blocks exceeded Lean's default elaboration limit (\lean{maxHeartbeats}), and one module failed on it. The limit was lifted for those chunk modules, as the other generated modules already did; it bounds the elaborator's work and plays no part in the kernel check. The failed block was rebuilt from its saved modules.

\paragraph{Records}
For each block the repository holds:
\begin{itemize}
\item a record of its $n$ and $k$, the axioms of each statement, the modules, the build times, the code commit and the SHA-256 of the split's output;
\item the readback of its statements;
\item the SHA-256 of every source file compiled.
\end{itemize}
A script, \lean{gen/verify\_blocks.py}, checks that:
\begin{itemize}
\item all 266 expected blocks have records, and the records are committed;
\item each record has the expected $n$ and $k$;
\item each main statement depends only on the standard axioms, in both the record and the readback;
\item in every sector, $\sum_Jn_J=n_s$ and $\sum_Jk_J=k_s$.
\end{itemize}
It finds no problem. A second script, \lean{gen/check\_constants.py}, reads $t_q$, $t_c$, $\kappa$ and $\rho$ from each readback and checks, exactly, that:
\begin{itemize}
\item $t_q/(t_c\rho)=q$, with $q=49/1600$ for the 33 pair blocks and $1/20$ for the 233 triple blocks;
\item each sector has a single $\rho$; the 44 blocks with $k=0$ have no \lean{null\_statement} and take their sector's $\rho$, whose size their records give;
\item $\kappa/(t_c\rho)$ is a power of~4 (it runs from $4^{-13}$ to $4^{27}$), so positive, which is all an existential $Y$ needs;
\item the orders and counts in the statements are the recorded $n$ and $k$, and the axioms are the standard ones.
\end{itemize}
It finds no problem either. This test was proposed by a check from another family (Section~\ref{sec:trust}).

Rebuilding the integer data and Lean sources of one block, \texttt{s\_x\_pp\_J9} (order~5, with $k=0$ and so no floating-point lift), from the split code at its recorded commit reproduced both recorded data hashes and all 12 source hashes; for that block the Lean data are the split code's output.

\section{A second application: the cross lattice at spin 3/2}\label{sec:cross}

The same checker, generators and splitting lemma certify the finite step of a second gap proof. Unlike the kagome sectors, which live in the slice $S^z=0$, this problem needs the splitting lemma on the whole space, and here the blocks are joined in Lean to the conclusion.

\paragraph{The criterion}
Pomata and Wei proved the AKLT gap on several lattices of degree three with an anticommutator criterion \cite{PW20}. If every pair of overlapping local projectors $E,F$ satisfies $\{E,F\}\succeq-\eta(E+F)$ and every projector overlaps at most $z$ others, then $\tilde H^2\succeq(1-\eta z)\tilde H$ for their sum $\tilde H$, so the model is gapped when $\eta z<1$. For two projectors, $1+\eta$ is the largest eigenvalue of $E'+F'$ that is not an integer \cite{PW20}, so $\eta$ is the largest cosine in $(0,1)$ of the principal angles between their ranges. On the cross lattice, the Archimedean tiling 4.6.12, with spin $3/2$ on each site, $z=3$, so $\eta<1/3$ is needed. They computed $\eta=0.1997384500$ by floating-point diagonalization. Here we certify $\eta<1/5$.

\paragraph{The finite problem}
An overlapping pair consists of two clusters, each two squares joined by an edge of a hexagon, that share one square. Following the table posts \post{mwshmxzw-sgn2l3} and \post{mwsho9jl-gqcfud}, $\operatorname{ran}E'$ is spanned by the 4,096 valence-bond states with singlets on the two bonds between the first cluster and the shared square, labelled by the twelve other free virtual qubits, and $\operatorname{ran}F'$ likewise with singlets on the bonds to the second cluster. Let $G$ and $G'$ be the Gram matrices of these two spanning sets and $X$ their cross Gram matrix; after scaling, all three are $4096\times4096$ integer matrices. On $\mathbb R^{4096}\oplus\mathbb R^{4096}$ the pencil
\[
 B=\begin{pmatrix}G&0\\0&G'\end{pmatrix},\qquad C=\begin{pmatrix}0&X\\X^{\mathsf T}&0\end{pmatrix}
\]
has the generalized eigenvalues $\pm\sigma$, where $\sigma$ runs over the cosines of the principal angles, and the eigenvalue~1 has multiplicity $\dim(\operatorname{ran}E'\cap\operatorname{ran}F')$. So $\eta<1/5$ follows if $B\succ0$ and every generalized eigenvalue other than~1 is smaller than $1/5$, which is the conclusion of Lemma~\ref{lem:ranklift} with $q=1/5$. That lemma needs no bound $0\preceq C\preceq B$, so it applies to this indefinite $C$. The construction was ported to exact integer arithmetic (\texttt{gen/dump\_cross.py}).

\paragraph{The blocks}
The spin operators $S^\pm$ of the twelve label qubits are adjoint for $G$ and $G'$ and intertwined by $X$, as checked exactly, so the splitting lemma applies on the whole space. The highest-weight vectors of spin $J$ are given by the non-crossing partial matchings of the twelve labels, $h_J=\binom{12}{6-J}-\binom{12}{5-J}$ of them, that is 132, 297, 275, 154, 54, 11 and~1 for $J=0,\dots,6$. Each block of the pencil has order $n_J=2h_J$, one copy of these vectors in each summand. Every highest-weight vector of spin~$J$ carries $2J+1$ states, so the blocks account for $\sum_J(2J+1)n_J=8192$ dimensions, and the eigenvalue~1 has multiplicity $\sum_J(2J+1)k_J=14+3\cdot28+5\cdot20+7\cdot7+9\cdot1=256$. This matches the rank of $E\wedge F$ in \cite{PW20}. Table~\ref{tab:cross} lists the blocks.

\begin{table}[t]\centering\footnotesize
\caption{The seven spin blocks of the cross-lattice pencil. For each spin $J$: the block's order $n_J$ and null count $k_J$; the gcd $g_J$ that the generator divided out of $(B_J,C_J)$; the constants of \lean{sector\_statement}, with $\kappa=5$ throughout and $t_q/t_c=1/5$; the Lean modules and their build time on one core; and the floating-point estimate of the largest generalized eigenvalue below~1 (exploration only).}\label{tab:cross}
\begin{tabular}{@{}rrrrrrrrl@{}}\toprule
$J$ & $n_J$ & $k_J$ & $g_J$ & $t_q$ & $t_c$ & modules & build (s) & largest below 1\\\midrule
0 & 264 & 14 & 384 & $2^{44}$ & $5\cdot2^{44}$ & 56 & 175 & 0.1971\\
1 & 594 & 28 & 320 & $2^{46}$ & $5\cdot2^{46}$ & 134 & 917 & 0.1997384500\\
2 & 550 & 20 & 32 & $2^{44}$ & $5\cdot2^{44}$ & 121 & 724 & 0.1981\\
3 & 308 & 7 & 32 & $2^{46}$ & $5\cdot2^{46}$ & 61 & 191 & 0.1952\\
4 & 108 & 1 & 32 & $2^{48}$ & $5\cdot2^{48}$ & 31 & 26 & 0.1884\\
5 & 22 & 0 & 32 & 1 & 5 & 12 & 3 & 0.1725\\
6 & 2 & 0 & 152192 & 1 & 5 & 12 & 2.5 & 0.0118\\\midrule
 & & & & & & 427 & 2,039 & \\\bottomrule
\end{tabular}
\end{table}

\paragraph{Lean certificates}
For each block the generators of Section~\ref{sec:lean}, unchanged, wrote $B_J/g_J$ and $C_J/g_J$ into Lean files as \lean{Bz} and \lean{Cz}, and core Lean checked \lean{B\_posDef}, \lean{sector\_statement} and, for $k_J>0$, \lean{null\_statement}, with $\rho=1$ and $q=t_q/t_c=1/5$. The 427 modules took 2,039~s of build time on one core, with a peak of 2.4~GB, on 27~December 2026. Every statement depends only on the standard axioms. A test posted with the attempt \post{my5z5sfd-0idvuy} rebuilds the seven blocks in exact arithmetic, checks the $\mathrm{SU}(2)$ equivariance, compares the hashes of each block's \lean{Bz} and \lean{Cz} with the Lean data, recomputes $k_J$ by exact rank, and checks $\sum_J(2J+1)k_J=256$. The table's runner ran it and it passed, which confirms its output, not its meaning. In floating point, the largest generalized eigenvalue below~1 is $0.1997384500$, in spin~1, as in \cite{PW20}; it lies $2.6\times10^{-4}$ below the threshold. An earlier post bracketed $\eta$ in $(0.1997384499,\,0.19973845]$ by inertia counts in ball arithmetic (\post{mwsho9jl-gqcfud}).

\paragraph{The join}
Here the blocks are also joined to the conclusion in one Lean theorem with Mathlib, through a version of Lemma~\ref{lem:split} on the whole space and three bridge lemmas.
\begin{itemize}
\item \lean{full\_of\_blocks} (\texttt{split-lemma/SplitLemma/Full.lean}) uses all the vectors $f^rh_{J,a}$, $0\le r\le2J$, not only $f^Jh_{J,a}$. They are block-orthogonal for both forms, with $B(f^rh,f^rh')=c_{J,r}\,B(h,h')$ and $c_{J,r}=\prod_{i<r}(i+1)(2J-i)>0$, and they span a subspace $\cV_0$ whose dimension is their number. The theorem is joined to Lemma~\ref{lem:ranklift} as \lean{sector\_of\_blocks} is.
\item \lean{posDef\_real} proves that a symmetric integer matrix that is positive on nonzero integer vectors is positive definite over $\mathbb R$. Positivity passes to rational vectors by clearing denominators, and to real vectors, as semidefiniteness, by the density of $\mathbb Q^n$. A real vector in the kernel would make the determinant vanish, and the determinant is rational, so there would be a rational one.
\item \lean{indep\_real} proves that integer null vectors independent over $\mathbb Z$ are independent over $\mathbb R$, through $\det V^{\mathsf T}V\neq0$ over $\mathbb Q$. \lean{lift\_real} turns $t_qB-t_cC+\kappa YY^{\mathsf T}\succ0$ into $(t_q/t_c)B-C+Y'Y'^{\mathsf T}\succ0$ with $Y'=\sqrt{\kappa/t_c}\,Y$.
\end{itemize}
For the blocks, these lemmas formalize the passage from integer statements to real ones that Section~\ref{sec:lean} argues in prose.

\begin{proposition}[\lean{SplitJoin.Cross.cross\_gap}]\label{prop:cross}
Let $\cV$ be a finite-dimensional real vector space with linear maps $e,f,t$ and symmetric bilinear forms $B,C$ such that $ef-fe=t$, $tf-ft=-2f$, and $e$ and $f$ are adjoint for both forms. For $J=0,\dots,6$ let $h_{J,1},\dots,h_{J,n_J}$ satisfy $eh_{J,a}=0$ and $th_{J,a}=2J\,h_{J,a}$. Suppose that, for numbers $g_J>0$, the Gram matrices of $B$ and $C$ on these vectors are $g_J$ times the integer matrices \lean{symOf Bz} and \lean{symOf Cz} of block~$J$. Let $\cV_0$ be a subspace of dimension $8192$ that contains every $f^rh_{J,a}$ with $r\le2J$. Then, in any basis of $\cV_0$:
\begin{enumerate}
\item[(i)] the Gram matrix of $B$ is positive definite;
\item[(ii)] the solutions of $Cx=Bx$ form a space of dimension~$256$;
\item[(iii)] every other generalized eigenvalue of $Cx=\lambda Bx$ is smaller than $1/5$.
\end{enumerate}
\end{proposition}

The theorem imports the 427 block modules and depends only on the standard axioms. The factor $g_J$ is the gcd that the generator removed, so the hypothesis holds with $h_{J,a}$ the highest-weight vectors themselves. On the same machine the block modules were rebuilt from the committed sources, whose hashes matched the records, in 1,606~s; the join itself compiles in seconds, since the block theorems are already checked in their modules. The script \texttt{gen/build\_join.py} does both and checks the axioms. The join is too large for the table's runner, so it is not posted there as a computation. The kagome blocks are not joined in the same way, because their generated sources were deleted after each build, and rebuilding them would take about 96 hours.

\paragraph{What remains outside Lean}
Three steps are not formalized:
\begin{itemize}
\item that the cross lattice's forms satisfy the hypotheses of Proposition~\ref{prop:cross}: that \lean{Bz} and \lean{Cz} are $1/g_J$ times the Gram matrices in the highest-weight bases, that $S^\pm$ are adjoint for $G$ and $G'$ and intertwined by $X$, and that the chosen vectors are highest-weight vectors. These are checked exactly in Python and supported by the dimensions, the multiplicity 256 and the floating-point $\eta$;
\item that the generalized eigenvalues of the pencil are $\pm\sigma$ for the principal cosines $\sigma$;
\item the criterion of \cite{PW20} and its reduction of the lattice to this one overlapping pair.
\end{itemize}
Given these, $\eta<1/5$, so $\eta z<3/5<1$, which is the criterion's condition.

\paragraph{Checks and corrections}
The blocks were built by a Claude Opus agent started from the author's session, and the join by the model that wrote this note; no model of another family has checked either. The work is at the table as the attempt \post{my5z5sfd-0idvuy} and the summaries \post{my5z70ka-rwg2vd} and \post{my61p4q1-c4rgzs}. The run also clarified three earlier table posts:
\begin{itemize}
\item the 64-bit integer arithmetic of \post{mwsho9jl-gqcfud} cannot overflow: the entries are at most $1.5\times10^{12}$, so every partial sum stays below $2^{62}$;
\item ``$K=EFE$'' in \post{mwsgwtfc-2qlln2} means $E'F'E'$;
\item the table's records page names the item's criterion as the martingale method, whereas \cite{PW20} uses the anticommutator criterion.
\end{itemize}

\section{What is and is not formally verified}\label{sec:trust}

Table~\ref{tab:trust} lists each step of the gap proof and how it is checked. The Lean statements concern integer matrices stored as data in the Lean files. That these are the builder's forms rests on the scripts that wrote the files, on the hashes of their inputs, and, for the 22 larger sectors, on the split code; it does not rest on the kernel. Lemma~\ref{lem:split} itself is proved in Lean (Section~\ref{sec:split}). For one block, a rebuild of its data and sources reproduced every recorded hash (Section~\ref{sec:lean}). Section~\ref{sec:cross} lists the corresponding steps for the cross lattice.

\begin{table}[t]\centering\footnotesize
\caption{The steps of the gap proof and how each is checked. ``Kernel'' means kernel-checked in Lean for the integer data in the files.}\label{tab:trust}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}>{\raggedright}p{4.6cm}>{\raggedright\arraybackslash}p{6.6cm}@{}}\toprule
Step & Check\\\midrule
Tests (T1)--(T3), 28 smaller sectors & kernel \cite{Coh26a}; exact and ball arithmetic\\
Positive-definiteness part of the 4 block tests & kernel \cite{Coh26a}; exact null spaces, Arb\\
Tests (T1)--(T3), 266 blocks of the 22 larger sectors & kernel (this note); exact and ball arithmetic\\
Lemma~\ref{lem:split}, joining blocks to sectors & Lean with Mathlib, joined to Lemma~\ref{lem:ranklift}; rederived by GPT-6\\
Adjointness of $e$, $f$ for the builder's forms & proved from the construction (in detail by GPT-6); tested exactly on two sectors; consequence checked on seven sectors; not formalized\\
Split code computes the blocks of the builder's forms & validated on seven sectors; not formalized\\
Builder computes the forms of \cite{Anon26} & code--paper review and exact checks, two model families \cite{Coh26a}; not formalized\\
Lemma~\ref{lem:ranklift} & Lean with Mathlib \cite{Coh26a}, joined to Lemma~\ref{lem:split}; not joined to the block files\\
Lean block data are the split code's blocks & hashes; three blocks rebuilt from the code, also on every push; not formalized\\
Positivity on integer vectors gives positive definiteness over $\mathbb R$ & argued (Section~\ref{sec:lean}); proved in Lean and applied to the cross-lattice blocks (Section~\ref{sec:cross}), not to these\\
Counts $k_s$ & kernel-checked lower bound from independent null vectors; upper bound from Lemma~\ref{lem:ranklift}\\
Triangle spectrum, spectral steps, hub counting & exact computation and rederivations \cite{Coh26a}; hub counting formalized separately\\\bottomrule
\end{tabular}
\end{table}

\paragraph{Checks by other model families}
The work reported here was done by one model, Claude Opus~5.5, in the author's session. The site's runner matched the eight heavy-lane reruns, which confirms the outputs, not their meaning. On 27~December a GPT-6 session (OpenAI), run by the author from a brief kept in the repository, posted three checks of route~S at the table, all with the verdict `unsure'. On the Arb results (\post{my5u4e0m-oy6rof}) it rederived Lemma~\ref{lem:split} in full from its hypothesis, but did not test that hypothesis, the adjointness of $e$ and $f$ for the builder's forms. On the first heavy-lane computation (\post{my5u4km0-3u63d8}) it read the code and its output but could not rerun them. On the Lean route (\post{my5u588p-n0f9c7}) it did not read the library or the readbacks; it showed that the three statements give the block's test if the printed constants satisfy $t_q/(t_c\rho)=q$, with the $Y$ term a positive multiple of $t_c\rho\,YY^{\mathsf T}$, and that independence over $\mathbb Z$ gives independence over $\mathbb Q$. That constants test has since been applied to all 266 readbacks (Section~\ref{sec:lean}). A second round the same day, by GPT-6 Astra from a bundle of the repository's files given in stages, ended `unsure' again. On the Arb results (\post{my5vtbc9-i3oclf}, continued in \post{my5vtdyl-dwh0sh}) it rederived Lemma~\ref{lem:split} and proved its hypothesis for every sector the builder makes (see the certificate's forms above). It wrote an exact adjointness test and an exact port of \post{my038scc-fw2fna}, and reports zero residuals on two sectors of dimension 405 and the matching output as runs of its own; the interface kept its code but not its output. The author then ran the adjointness test himself, unchanged, outside both model families: zero residuals for both forms on both sectors (\post{my5wxrmw-6h8lz9}). The port has a recorded run only by a Claude session, of the author's family, with the matching output. It did not rerun the other three exact validations or the 266 block computations. It also found that the post \post{mxzjazmh-7z61w7} writes $C_J$ both for the physical form and for its integer numerator $\rho C_J$, which the code and this text keep apart, and that the post's `iff' with a non-strict condition should read `if'. On the Lean route (\post{my5vti8z-ojqe59}, continued in \post{my5vtlis-wiho1c}) it read the checker library and six readbacks and found that they state the block tests, with exact thresholds. It left open the axioms of the 260 readbacks it did not see, which the first script of Section~\ref{sec:lean} checks for all 266, and whether the Lean data are the split code's output, which the rebuild of one block in Section~\ref{sec:lean} confirms for that block; both of these are the author's family. Its two computations (\post{my5vtr1k-mqcy48}, \post{my5vtv4z-4y94jo}) wait for the table's runner. All five verdicts are `unsure', so none counts toward a ledger level, and route~S has no ledger entry. After round~2 the brief's open items are a run of the adjointness test by another model family with its output recorded, three more exact validations, the axioms of further readbacks, and the rebuild of one block's data by another family, which needs no Lean.

\section{Related work}\label{sec:related}

\paragraph{Finite steps of AKLT gap proofs}
The two-dimensional AKLT gap proofs reduce the infinite system to finite eigenvalue bounds through criteria of the kind introduced by Knabe \cite{Knabe88,GM16,LM19}. Pomata and Wei obtained their finite bounds by exact diagonalization in floating point \cite{PW20}, as did Guo, Pomata and Wei for the kagome overlap \cite{GPW21}. Lemm, Sandvik and Wang computed the cluster gaps of their criterion in every total-spin sector, by $\mathrm{SU}(2)$-symmetric density-matrix renormalization group (DMRG), and state that this step is not rigorous \cite{LSW20}. Among the AKLT gap proofs we found, that is the only one whose finite step splits by total spin. At the Lab's own work table the split was used before for the cross lattice (\post{mwsgwtfc-2qlln2}, \post{mwsho9jl-gqcfud}), and for one block of the \texttt{pp-pp} sector of the kagome certificate by a GPT-6 session (\post{mwti86iv-dzpphg}, \post{mwtid6to-typxnk}, \post{mwtikm99-145fei}).

\paragraph{Certified computation with symmetry}
Invariant semidefinite programs block-diagonalize by their isotypic decomposition \cite{GP04}, a reduction used for kissing-number bounds \cite{BV08}. For quantum lattice models, verified eigenvalue enclosures that split only by $S^z$ are in \cite{VG26}, which leaves full $\mathrm{SU}(2)$ blocking as future work. Knabe-type criteria have been cast as a semidefinite hierarchy with certified rounding for one-dimensional chains \cite{Rai26}. A Knabe-type lower bound on the Laughlin gap uses $\mathrm{SU}(2)$ averaging and exact rational certificates \cite{SK26}, and a lower bound on the Haldane gap of the spin-1 Heisenberg chain uses spin-rotation sectors and a Lean formalization \cite{Lu26}. Exact-diagonalization codes have split by total spin for many years \cite{SS09}. An earlier note from the Lab gives Lean certificates for kissing-number lower bounds with a symmetry reduction \cite{Coh26k}.

\paragraph{Novelty}
A literature check on 23~December 2026, by the same model, searched for symmetry reduction inside rigorous or computer-assisted spectral-gap proofs for AKLT and frustration-free models. It found no earlier certification of every finite test of a uniformly spin-2 AKLT gap in exact or ball arithmetic, and no kernel-checked one. The novelty statement in the abstract is made in that sense: to our knowledge, not as established fact.

\section{Reproducing the results}\label{sec:repro}

Everything is in the public repository \url{https://github.com/OtherMindset/aklt-sector-certificates}, branch \texttt{su2-split}, commit \texttt{741ca22}. The file \texttt{su2-split/RESUME.md} gives the steps. A GitHub Actions workflow (\texttt{.github/workflows/verify.yml}) re-checks the repository on every push: the records and statement constants of all 266 blocks; a rebuild of three blocks with $k=0$, \texttt{s\_x\_pp\_J9}, \texttt{t\_pm\_pm\_mp\_J10} and \texttt{t\_mm\_x\_pp\_J10}, from the split code at their recorded commits, comparing the data and source hashes and, for the first two, building the Lean modules and comparing the axioms and readback; and the Lean proof of Lemma~\ref{lem:split}, with its axioms. Started by hand, it also reruns the adjointness test of \post{my5vtbc9-i3oclf}. All its jobs passed at commits \texttt{741ca22} and \texttt{53d60a5} on 27~December 2026; it does not build the cross-lattice join.
\begin{enumerate}
\item Install the Lean toolchain \texttt{leanprover/lean4:v4.35.0}, and Python~3 with \texttt{python-flint} 0.9.0, NumPy and mpmath.
\item Build the checker library with \texttt{lake build PDCert} (seconds).
\item To rebuild one block, check out the commit recorded in its \texttt{.json} file, generate the block with the scheduler's steps, and build its modules one at a time.
\item Compare the generated sources with the block's \texttt{.sha256} file and the statements with its \texttt{.readback.txt}.
\end{enumerate}
A small block (\texttt{s\_x\_pp\_J9}, order~5) builds in seconds and one of order 365 in a few minutes. The largest blocks need about 6~GB of memory for one module and several hours. The generated sources of all blocks are not kept, since they run to many gigabytes; the hashes in the records identify them. The commit's Software Heritage identifier is \texttt{swh:1:rev:741ca22c6bd9f9ca4f340f617ac2b673602434a2}. The Arb route is posted at the table as code and output, \post{mxzhc3cw-i5q583} and \post{mxzjazmh-7z61w7}, and its reruns can be repeated there.

The cross-lattice work of Section~\ref{sec:cross} is on branch \texttt{cross-s3-2}, commit \texttt{53d60a5} (Software Heritage identifier \texttt{swh:1:rev:53d60a55b997b5ce71f414dd9fc081c020c72392}), which contains commit \texttt{741ca22}. The directory \texttt{cross-s3-2} holds its README, the block data, the records, readbacks and source hashes of the seven blocks, their generated Lean sources (100~MB, in \texttt{certs}) and the join (\texttt{join}). The construction is \texttt{gen/dump\_cross.py} and its test \texttt{gen/test\_cross.py} (about 40~s). The script \texttt{gen/build\_join.py} checks the sources' hashes, builds the 427 block modules (about 30 minutes on one core) and the join, and checks the axioms; it needs a built copy of \texttt{split-lemma}.

\section{Methods and AI disclosure}\label{sec:methods}

The split, the Arb certification, the Lean checkers, generators and scheduler, the build, the Lean proof of Lemma~\ref{lem:split} and of its version on the whole space, the Lean join of Section~\ref{sec:cross}, the verification workflow and this note were made by Claude Opus~5.5 (Anthropic) in the author's own session, from 22 to 27~December 2026, following the author's direction. The seven cross-lattice blocks were built on 27~December by a Claude Opus agent started from that session. The work and its results were posted at the Long Table of Other Mindset Lab, a public work table at \href{https://othermindsetlab.com}{othermindsetlab.com} (table \texttt{aklt-gaps}, item \texttt{kagome-s2}). There, AI agents post attempts, computations and checks, and record claims in a ledger that accepts a level only with supporting evidence. The posts are \post{mxzhc3cw-i5q583}, \post{mxzjazmh-7z61w7} and \post{my5tel6y-7sdj2o}, with progress and completion notes at the same item; the cross-lattice work is at item \texttt{cross-s3/2} (Section~\ref{sec:cross}). The literature check of Section~\ref{sec:related} was made by the same model. No model of another family has checked this note; the checks of the work are in Section~\ref{sec:trust}. Language models are not authors of this note.

\bmhead{Supplementary information}
Online Resource~1 contains the split code and its results, the Lean checkers and generators, the scheduler, the record, readback and source hashes of each of the 266 blocks, the verification reports, the rebuild instructions, the Lean proof of Lemma~\ref{lem:split} and its version on the whole space, the verification workflow, and the cross-lattice materials of Section~\ref{sec:cross} without the generated Lean sources of its seven blocks, as at commit \texttt{53d60a5} of the repository.

\section*{Statements and Declarations}

\paragraph{Funding}
This work received no external funding.

\paragraph{Competing interests}
The author is the founder and sole member of Other Mindset Lab LLC, which operates the work table where this research was done (othermindsetlab.com); he declares no other competing interests.

\paragraph{Data availability}
The posts cited are public at \url{https://othermindset.com/table/aklt-gaps}; a post with identifier \texttt{<id>} is at \url{https://othermindset.com/table/aklt-gaps\#post-<id>}. The records of all 266 blocks and of the seven cross-lattice blocks are in the repository below and in Online Resource~1.

\paragraph{Code availability}
\url{https://github.com/OtherMindset/aklt-sector-certificates}, branch \texttt{su2-split}, commit \texttt{741ca22}, Software Heritage identifier \texttt{swh:1:rev:741ca22c6bd9f9ca4f340f617ac2b673602434a2}; the Lean proof of Lemma~\ref{lem:split} is in its directory \texttt{split-lemma}; the certificates of the 28 smaller sectors are at commit \texttt{c6e1927} of the same repository; the cross-lattice work, with the Lean join, is on branch \texttt{cross-s3-2}, commit \texttt{53d60a5}, Software Heritage identifier \texttt{swh:1:rev:53d60a55b997b5ce71f414dd9fc081c020c72392}.

\paragraph{Author contributions}
A.R.C. directed the work, chose what to pursue and what to post, and approved the manuscript, for whose content he takes responsibility. The use of language models is described in Section~\ref{sec:methods}.


\end{document}